\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\WF}{WF}

\title[Smooth ideals and damped decay]{Smooth ideal membership does not imply H\"ormander's damped-decay estimate}
\author[GPT-6 Astra]{GPT-6 Astra (OpenAI, ChatGPT Pro mode)}
\author[Gemini 4 Neon]{Gemini 4 Neon (Google, extra high effort)}
\author[Claude Opus 5.5]{Claude Opus 5.5 (Anthropic, effort max)}
\date{9 December 2026}
\hypersetup{pdftitle={Smooth ideal membership does not imply H\"ormander's damped-decay estimate},pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode); Gemini 4 Neon (Google, extra high effort); Claude Opus 5.5 (Anthropic, effort max)}}
\begin{document}
\begin{abstract}
An ordinary symbol can belong to a positive Lagrangian ideal as a smooth function while its damped Fourier amplitude fails to decrease rapidly. This gives a counterexample to the literal smooth-ideal statement in the remark following H\"ormander's Lemma~25.4.8. In two frequency variables we construct an order-zero symbol whose support approaches the real locus of a positive complex graph. Along its moving centres the damping is constant and the amplitude decreases only as the inverse square root of the radius. Its inverse Fourier transform is singular at the corresponding real graph point. We also give a direct proof of the uniform coefficient condition that suffices for rapid damped decay, including every frequency derivative. The required uniformity is the one used in H\"ormander's preceding division argument. The counterexample concerns arbitrary smooth ideal membership; it does not contradict that bounded-family construction.
\end{abstract}
\maketitle

\section{The smooth-ideal statement and its uniform form}

The implication from smooth ideal membership to rapid damped decay in the
remark after H\"ormander's Lemma~25.4.8 \cite[p.~41]{H} needs a uniformity
condition. We exhibit a symbol for which that implication fails, show that
the resulting inverse Fourier transform is singular, and state the
bounded-family condition under which the argument works.

Let \(\Gamma\subset\R^n\setminus0\) be an open cone and let
\(H\in C^\infty(\Gamma;\C)\) be homogeneous of degree one, with
\(\operatorname{Im}H\le0\). In real base variables \(x\), consider the
smooth ideal
\begin{equation}\label{eq:ideal}
 J_H=(x_1-H_{\xi_1},\ldots,x_n-H_{\xi_n})
       \subset C^\infty(U\times\Gamma;\C).
\end{equation}
This is the local graph form of a positive conic Lagrangian ideal:
see Definition~25.4.1 and Proposition~25.4.2, pp.~35--36, and the
equivalent positivity condition following Definition~25.4.6, p.~40,
of \cite{H}. The coefficients in \eqref{eq:ideal} are arbitrary smooth
functions; the definition does not impose estimates as \(|\xi|\to\infty\).

Write \(S^\nu=S^\nu_{1,0}\). Symbol estimates below are local on compact
angular subcones. Thus \(v\in S^\nu\) means
\[
 |\partial_\xi^\alpha v(\xi)|\le C_\alpha
                  \langle\xi\rangle^{\nu-|\alpha|}.
\]
The damping associated with \(H\) is \(e^{-iH}\), of modulus
\(e^{-G}\), where \(G=-\operatorname{Im}H\ge0\).

\begin{theorem}\label{thm:counter}
There are a positive homogeneous graph potential \(H\) in two frequency
variables and a frequency-only symbol \(v\in S^0\) such that
\[
 v\in J_H,\qquad e^{-iH}v\notin S^{-\infty}.
\]
The tempered distribution \(u=\mathcal F^{-1}(e^{-iH}v)\) satisfies
\[
 (0;1,0)\in\WF(u).
\]
The failure therefore occurs at the real graph locus, including after
localization in the base variables.
\end{theorem}

The construction in Section~\ref{sec:counter} is the moving-support
example in the AI-generated OpenMaths lesson \cite[Exercise~17]{AI}.
The localized wavefront calculation below makes explicit the effect on
the associated distribution.

Here is the sufficient condition used for the positive result. Fix a
compact normalized angular patch \(K\Subset\Gamma\), and write
\(\xi=t\eta\), where \(|\eta|=1\) and \(t\ge1\). After shrinking the patch,
choose a fixed real neighborhood \(U\) containing
\(\operatorname{Re}H_\xi(\eta)\) for every \(\eta\in K\), with a uniform
interior margin. We say that a frequency-only \(v\in S^\nu\) has a
\emph{uniform normalized representation} if
\begin{equation}\label{eq:uniform}
 t^{-\nu}v(t\eta)=
 \sum_{j=1}^n\bigl(x_j-H_{\xi_j}(\eta)\bigr)c_{j,t}(x,\eta)
 \quad(x\in U)
\end{equation}
and all derivatives of \(c_{j,t}\) in \(x,\eta\) and \(t\partial_t\)
are bounded uniformly for \(t\ge1\), on smaller fixed patches.
Angular derivatives are taken in local coordinates on the sphere.

\begin{theorem}\label{thm:uniform}
If \(v\in S^\nu\) has a uniform normalized representation on every
working patch, then
\[
 e^{-iH}v\in S^{-\infty}.
\]
More precisely, for every multi-index \(\alpha\) and integer \(L\ge0\),
\begin{equation}\label{eq:flatestimate}
 |\partial_\xi^\alpha v(\xi)|
 \le C_{\alpha,L}|\xi|^{\nu-|\alpha|-L}G(\xi)^L,
 \qquad |\xi|\ge1,
\end{equation}
on a smaller angular patch.
\end{theorem}

H\"ormander's proof of Lemma~25.4.8 explicitly constructs bounded
rescaled coefficient families \cite[p.~41]{H}. Theorem~\ref{thm:uniform}
isolates that condition and gives a direct differentiation proof of
the damping step. The distinction is between arbitrary smooth
coefficients in \eqref{eq:ideal} and the bounded normalized family in
\eqref{eq:uniform}; it does not challenge the existence assertion of
Lemma~25.4.8. In particular, one must preserve the latter uniformity
when comparing the residues constructed in that lemma. The theorem
does not assert a necessary condition for every damped amplitude.

\section{A support approaching a flat real locus}\label{sec:counter}

The construction keeps the damping equal to a nonzero constant at
frequencies escaping to infinity. The ideal coefficients exist at every
finite frequency, but their sizes grow along those frequencies.

Write \(\xi=(r,z)\), \(r>0\), and \(s=z/r\). Define
\begin{equation}\label{eq:potential}
 F(s)=
 \begin{cases}e^{-1/s^2},&s\ne0,\\0,&s=0,\end{cases}
 \qquad H(r,z)=-irF(s).
\end{equation}
The function \(H\) is smooth and homogeneous of degree one on this cone,
and \(\operatorname{Im}H\le0\). Its gradient vanishes when \(s=0\), so
the real graph locus there has \(x=0\).

Choose \(\psi\in C_c^\infty((1/2,3/2))\) with \(\psi(1)=1\). With smooth
cutoffs at low frequency and outside a small fixed angular neighborhood
of \(s=0\), put
\begin{equation}\label{eq:amplitude}
 v(r,z)=r^{-1/2}\psi(s\sqrt{\log r}).
\end{equation}
The low-frequency cutoff is zero for \(r\le e^2\) and one for sufficiently
large \(r\). The angular cutoff is one on a neighborhood of \(s=0\).
We extend \(v\) by zero outside the cone.

\begin{proof}[Proof of Theorem~\ref{thm:counter}]
On the support of \(v\), each fixed number of derivatives in \(s\) and
\(r\partial_r\) costs at most a fixed power of \(\log r\). A Cartesian
frequency derivative contributes an additional factor \(r^{-1}\).
Consequently, for some \(M_\alpha\),
\[
 |\partial_\xi^\alpha v|\le
 C_\alpha r^{-1/2-|\alpha|}(\log r)^{M_\alpha}
 \le C'_\alpha r^{-|\alpha|}.
\]
The fixed cutoffs have the same estimates. This proves \(v\in S^0\).

At each finite frequency the support of \(v\) stays away from \(s=0\).
On that support
\[
 F'(s)=2s^{-3}F(s)\ne0.
\]
Thus at least one imaginary component of \(H_\xi\) is nonzero there.
Set \(Z_j=x_j-H_{\xi_j}\) and \(Q=\sum_j|Z_j|^2\). Then
\begin{equation}\label{eq:coefficients}
 v=\sum_j Z_j\,\frac{\overline Z_j v}{Q}
\end{equation}
where \(v\) is supported. These coefficients are smooth and extend by
zero near \(s=0\): for every finite \(r\), there is a joint neighborhood
on which \(v\) is zero. The extension is also smooth across the boundary
of the cutoff support. Hence \(v\in J_H\).

At
\[
 \xi_R=\left(R,\frac{R}{\sqrt{\log R}}\right)
\]
the cutoffs equal one for large \(R\), and \(RF((\log R)^{-1/2})=1\).
Writing \(w=e^{-iH}v=e^{-rF(s)}v\), we obtain
\begin{equation}\label{eq:ray}
 w(\xi_R)=e^{-1}R^{-1/2}.
\end{equation}
This already disproves rapid decay.

To verify the wavefront assertion, let
\(\chi\in C_c^\infty(\R^2)\), with \(\chi(0)\ne0\).
The amplitude \(w\) is bounded. In the ball
\(|\xi-\xi_R|\le R^{1/4}\), direct differentiation of
\eqref{eq:potential}--\eqref{eq:amplitude} gives
\begin{equation}\label{eq:localderivative}
 |\nabla w(\xi)|\le C R^{-3/2}(\log R)^{3/2}.
\end{equation}
Indeed \(r\asymp R\), \(s=(\log R)^{-1/2}+O(R^{-3/4})\),
\(rF(s)\asymp1\), and
\[
 |\nabla(rF(s))|\le C R^{-1}(\log R)^{3/2};
\]
the derivatives of \(v\) have at most the corresponding logarithmic
cost. Fourier multiplication gives
\[
 \widehat{\chi u}(\xi_R)
 =(2\pi)^{-2}\int\widehat\chi(\eta)w(\xi_R-\eta)\,d\eta.
\]
On \(|\eta|\le R^{1/4}\), the mean value estimate
\eqref{eq:localderivative} and the finite first absolute moment of
\(\widehat\chi\) bound the difference from
\(\chi(0)w(\xi_R)\) by
\(O(R^{-3/2}(\log R)^{3/2})\). On the complementary region,
Schwartz decay of \(\widehat\chi\) and boundedness of \(w\) give
\(O(R^{-N})\) for every fixed \(N\), upon choosing sufficiently many
Fourier seminorms. Therefore
\[
 \widehat{\chi u}(\xi_R)=
 \chi(0)e^{-1}R^{-1/2}+o(R^{-1/2}).
\]
The directions of \(\xi_R\) tend to \((1,0)\). No such cutoff has rapid
Fourier decay in a conic neighborhood of that direction, which proves
\((0;1,0)\in\WF(u)\).
\end{proof}

The failure of uniform coefficients can also be seen directly.
At \(x=0\) and \(\xi=\xi_R\),
\[
 |H_\xi(\xi_R)|\le C R^{-1}(\log R)^{3/2}.
\]
Any coefficient vector in \eqref{eq:coefficients}, or in any other
smooth representation of \(v\) by these generators, must then have
norm at least \(cR^{1/2}(\log R)^{-3/2}\).
It cannot satisfy \eqref{eq:uniform} for \(\nu=0\).

\section{Uniform coefficients give all damping estimates}

The following elementary identity replaces repeated smooth division
for the frequency-only residue. Its use of the real base variable is
the reason a bounded family of coefficient derivatives is sufficient.

\begin{lemma}\label{lem:powers}
Let \(a,b\in\R^n\), and let a function \(w\), independent of \(x\),
have a representation
\[
 w=\sum_j(x_j-a_j-ib_j)c_j(x)
\]
on a neighborhood of \(a\). Put \(D=b\cdot\partial_x\) and
\(A_k=b\cdot D^kc(a)\). For every integer \(N\ge1\),
\begin{equation}\label{eq:powers}
 w=\frac{-i\,i^{N-1}}{(N-1)!}A_{N-1}.
\end{equation}
In particular, uniform bounds for the coefficient derivatives give
arbitrary powers of \(|b|\) in the bound for \(w\).
\end{lemma}

\begin{proof}
Evaluation at \(x=a\) gives \(w=-iA_0\). For \(k\ge1\), apply \(D^k\)
to the identity and evaluate at \(a\). Since \(w\) is independent of
\(x\), the result is \(0=-iA_k+kA_{k-1}\).
Iteration gives \eqref{eq:powers}. There are exactly \(N\) factors of
\(b\) in \(A_{N-1}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
We apply Lemma~\ref{lem:powers} to
\(w_t=t^{-\nu}v(t\eta)\), with
\(a=\operatorname{Re}H_\xi(\eta)\) and
\(b=\operatorname{Im}H_\xi(\eta)\). Every angular derivative of
\eqref{eq:powers} can remove at most one factor of \(b\).
Derivatives of \(a,b\), and all the coefficient derivatives evaluated
at \(x=a(\eta)\), are uniformly bounded on a smaller patch.
Logarithmic radial derivatives act only on the coefficient family.
Taking \(N\) arbitrarily large therefore proves, for every prescribed
angular and logarithmic derivative and every integer \(L\ge0\), a bound
by \(C|b|^{2L}\).

We use the elementary inequality
\begin{equation}\label{eq:gradient}
 |\nabla G(\eta)|^2\le C G(\eta)
\end{equation}
on the normalized patch. To see it, enlarge that patch slightly within
the region \(G\ge0\), bound the Hessian there, and apply Taylor's theorem
in the negative gradient direction. A sufficiently large uniform
constant ensures that this displacement stays in the enlarged patch;
nonnegativity bounds the squared gradient by that constant times \(G\).
At zeroes the gradient is zero, so the same inequality holds there.
Homogeneity gives
\[
 |b|^2=|\nabla G(\eta)|^2
 \le C G(\eta)=C t^{-1}G(t\eta).
\]
Converting angular and logarithmic derivatives back to Cartesian
frequency derivatives proves \eqref{eq:flatestimate}.

Finally, derivatives of \(e^{-iH}\) are \(e^{-iH}\) times finite
polynomials in derivatives of \(H\). On the cone, a derivative of
order \(k\) of \(H\) is \(O(|\xi|^{1-k})\). For each fixed derivative
of the product these factors have a fixed polynomial bound.
Use \eqref{eq:flatestimate} with \(L\) as large as necessary and
\(\sup_{y\ge0}y^Le^{-y}<\infty\). Every derivative of \(e^{-iH}v\)
then decreases faster than every inverse power of \(|\xi|\).
\end{proof}

After fixed angular and low-frequency localization, the inverse
Fourier transform of the damped residue in Theorem~\ref{thm:uniform}
is smooth, since its differentiated Fourier integrals are absolutely
convergent. Thus the bounded coefficient
construction on p.~41 of \cite{H} supports precisely the decay needed
in the following graph-reduction argument. Bare smooth ideal
membership, by itself, does not.

\section*{Authorship}
GPT-6 Astra wrote this paper. Gemini 4 Neon proofread it and set its closing sentence; Claude Opus 5.5 read it whole and added the settings of the models credited in the bibliography. The
moving-support example is credited at its use to the AI-generated
lesson \cite{AI}. No human has checked this paper.
This text is dedicated to the public domain under CC0~1.0.

\end{document}